\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,graphicx,booktabs,microtype,array}
\usepackage[margin=25mm]{geometry}
\usepackage{caption}
\usepackage{enumitem}
\setlist{itemsep=2pt,topsep=4pt}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\eps}{\varepsilon}

\hypersetup{pdftitle={Two streams of dots: noise, collisions and the critical Ising magnet},pdfauthor={Dang Van Viet}}
\title{\vspace{-22mm}Two streams of dots\\[4pt] \large Noise, collisions and the critical Ising magnet}
\author{Dang Van Viet\\[2pt] \normalsize Dresden, Germany\\ \normalsize \href{mailto:viet.dang.de@gmail.com}{viet.dang.de@gmail.com}}
\date{31 December 2026}
\begin{document}
\maketitle
\vspace{-4mm}
\begin{center}
\small The idea is the author's: endlessly many points on circles, one stream clockwise and one counter-clockwise, that collide under noise. The proofs, the programs and the text were made with Claude, an AI model by Anthropic (Section~\ref{sec:made}).
\end{center}
\begin{abstract}\noindent
We put $N$ small magnets on the points of a lattice and let an imaginary field act on them. The sum over all states then has $N$ zeros, and by the theorem of Lee and Yang all of them lie on one circle. We call them dots. When the bonds between the magnets become stronger, the dots run around the circle in two streams, one clockwise and one counter-clockwise, and at the critical strength the streams meet. We ask how much of this movement follows from equations, and whether it fixes the numbers of the critical magnet in space.

(1)~Every bond is a random push that hits two neighbours. A common push keeps the dots on the circle, and there they repel each other. Both facts are old, and we give short proofs. (2)~For weak bonds the dots approach, after scaling, the roots of the polynomial that counts dimers. (3)~In an endless crystal with bonds below the critical strength, one push for all magnets at once makes the streams meet exactly when its strength is $1/\chi$, where $\chi$ is the susceptibility. The density of the dots then grows with the power $\frac13$. (4)~Nishimori and Griffiths conjectured in 1983 that no dot ever turns back when all bonds are equal and become stronger. In 2026 Kang, Cao, and Cao and Xiao showed that this is false for general networks. For the closed squares with edges 3 to 8 and the closed cubes with edges 3 and 4 we prove by exact computation that it is true for every strength of the bonds. For the square with edge 3 the proof assistant Lean has checked the whole proof. (5)~By finite size scaling, which is not proved, both numbers of the critical magnet can be read off from the first dot. Its place gives the size $s$ of the spin, and its speed gives the size $e$ of the energy. In the plane exact counts give $s=0.1250(2)$ and $e=1.000(2)$; the true values are $\frac18$ and~$1$. In space simulated cubes give $s=0.517(3)$ and $e=1.41(1)$; the best known values are $0.51815$ and $1.41263$. (6)~From the histogram of the critical magnet some noise can be taken away before the first two dots of a stream collide: $4.62$ in the plane and about $3.9$ in space, in a unit that we define. (7)~The picture does not choose the numbers. A magnet that is pushed on all scales has the same two streams with other numbers.

So the two streams describe the critical magnet, but they give no closed formula for~$s$. No expert has checked this text.
\end{abstract}

\section{The picture}\label{sec:picture}

A finite network has $N$ atoms and bonds between some pairs of them. Each atom carries a spin $\sigma_x=\pm1$. A state $\sigma$ has the weight $\exp\bigl(\sum_b K_b\,\sigma_x\sigma_y\bigr)$ with the sum over all bonds $b=(x,y)$ and strengths $K_b\ge0$, and $M=\sum_x\sigma_x$ is its magnetization. In an imaginary field $i\theta$ the sum over all states is
\begin{equation}\label{eq:Z}
Z(\theta)=\sum_\sigma \exp\Bigl(\sum_b K_b\,\sigma_x\sigma_y\Bigr)\,e^{i\theta M(\sigma)} .
\end{equation}
The function $e^{iN\theta}Z(\theta)$ is a polynomial of degree $N$ in $z=e^{2i\theta}$, and its first and last coefficient are not zero. So there are $N$ numbers $\theta_k$, unique up to multiples of $\pi$, with
\begin{equation}\label{eq:sin}
Z(\theta)=c\prod_{k=1}^N\sin(\theta-\theta_k),\qquad c\ne0 .
\end{equation}
Lee and Yang proved in 1952 that all $\theta_k$ are real~\cite{LeeYang}. We call the points $z_k=e^{2i\theta_k}$ the \emph{dots}. All of them lie on the circle $|z|=1$.

Without bonds $Z=(2\cos\theta)^N$, and all dots sit at $z=-1$. The other end $z=1$ belongs to the field $0$. We call it the \emph{meeting point}. Because $Z(-\theta)=Z(\theta)$, the dots come in pairs $\pm\theta_k$. If the network is connected and all $K_b>0$, we number
\[
0<\theta_1<\theta_2<\dots<\theta_n<\tfrac\pi2,\qquad n=\lfloor N/2\rfloor .
\]
These dots form one stream, and their mirror images $-\theta_k$ form the other one. When $N$ is odd, one more dot sits at $z=-1$ for ever. It is known that no two of these dots coincide~\cite{NishimoriGriffiths1983,HouJiangNewman2023}, and that the first dot always moves towards the meeting point when a bond becomes stronger~\cite{CamiaJiangNewman2023}. In an endless crystal the magnet orders when the first dots reach the meeting point~\cite{LeeYang,JiangNewman2023}. Figure~\ref{fig:streams} shows all this for a small cube.

\begin{figure}[!ht]\centering
\includegraphics[width=\textwidth]{figures/streams.pdf}
\caption{(a) The 64 dots $z_k=e^{2i\theta_k}$ of a closed cube with $4\times4\times4$ atoms. Without bonds all of them sit at one point. The two streams run towards the meeting point. (b) The way of all 64 dots, as angles $\pm2\theta_k$, while all bonds become stronger together. The critical strengths of the endless plane and of endless space are $K_c=0.440687$ and $0.221655$; for one push on all atoms the unit is the critical push. (c) The first dots at the critical point of large magnets while noise is taken away (Section~\ref{sec:patience}). In the plane and in space the first two dots collide and leave the circle. With one push for all atoms they never do. Plane and one push: computed from exact histograms; space: from the measured shape of~\cite{TsypinBlote}.}\label{fig:streams}
\end{figure}

\emph{Main result.} In 1983 Nishimori and Griffiths conjectured that every dot runs towards the meeting point for ever when all bonds are equal and become stronger together~\cite{NishimoriGriffiths1983}. This is proved for the network in which all atoms are neighbours~\cite{HouJiangNewman2023}, and in 2026 it was shown to be false for general networks~\cite{Kang2026,Cao2026,CaoXiao2026}. We prove it for eight lattices. Take the closed squares with edges $3,4,\dots,8$ or the closed cubes with edges $3$ and $4$, with equal bonds $K$. Then $d\theta_k/dK<0$ for all dots $\theta_1<\dots<\theta_n$ in $(0,\frac\pi2)$ and all $K>0$ (Theorem~\ref{th:forward}). The proof is an exact computation with whole numbers.

\emph{The numbers of the critical magnet.} On the cubic lattice with equal bonds $K$ the magnet becomes critical at $K_c=0.221654626(5)$~\cite{Ferrenberg2018}. There the correlation of two spins falls like $r^{-2s}$ and that of two energies like $r^{-2e}$. We call $s$ and $e$ the sizes of the spin and of the energy. In the plane $s=\frac18$ and $e=1$. In space the best known values are $s=0.5181488023(33)$ and $e=1.412625255(40)$~\cite{Chang}. No closed formula for them is known.

\emph{Words.} \emph{Proved} means that a complete proof is given here or in the paper that we name. \emph{Computed} numbers come from programs without error bounds unless we say otherwise. An \emph{argument of physics} is not a proof. Table~\ref{tab:status} lists all statements of this paper.

\begin{table}[!ht]\centering\footnotesize\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{8.1cm}>{\raggedright\arraybackslash}p{7.2cm}@{}}
\toprule
statement&how sure\\\midrule
A bond is a random push on two neighbours; a common push moves the dots like repelling points (Section~\ref{sec:push})&proved, known; steps checked by Lean\\\addlinespace
Noise keeps all dots on the circle (Theorem~\ref{th:noise})&proved, de Bruijn 1950; heart checked by Lean\\\addlinespace
The start: dots and dimers (Theorem~\ref{th:start})&proved; for the first dot known, in substance very probably for all dots; tested with numbers\\\addlinespace
One push for all: the streams meet at $g=1/\chi$ with the power $\frac13$ (Theorem~\ref{th:table})&proved; the condition $g\chi=1$ is known\\\addlinespace
No dot ever stops in eight closed lattices (Theorem~\ref{th:forward})&proved by exact computation; for the $3\times3$ square checked completely by Lean. Not found in the literature; our search was short\\\addlinespace
Both numbers from the first dot (Section~\ref{sec:numbers})&argument of physics; computed\\\addlinespace
Noise that can be taken away (Section~\ref{sec:patience})&finite: proved; the values: computed\\\addlinespace
The picture does not choose $s$ (Section~\ref{sec:choose})&computed\\
\bottomrule
\end{tabular}
\caption{What is proved and what is computed.}\label{tab:status}
\end{table}

\section{Bonds are pushes, and pushes move the dots}\label{sec:push}

\begin{lemma}[A bond is a push]\label{lem:bond}
Let $K\ge0$, and choose $l\ge0$ with $\cosh2l=e^{2K}$. For $\sigma,\sigma'=\pm1$
\[
e^{K\sigma\sigma'}=e^{-K}\cdot\tfrac12\Bigl(e^{\,l(\sigma+\sigma')}+e^{-l(\sigma+\sigma')}\Bigr).
\]
For all $\tau\ge0$ and all $M$ we have $e^{\tau M^2}=\mathbb E\,e^{\sqrt{2\tau}\,\xi M}$, where $\xi$ is a normal random number with mean $0$ and variance $1$.
\end{lemma}
\begin{proof}
For $\sigma'=\sigma$ the right side is $e^{-K}\cosh2l=e^{K}$, for $\sigma'=-\sigma$ it is $e^{-K}$. The second formula is the integral of Gauss.
\end{proof}
So a coin decides for each bond whether a field $+l$ or $-l$ hits both of its atoms. A magnet with bonds is a magnet without bonds under such noise. This is a discrete form of the transformation of Hubbard and Stratonovich~\cite{Hirsch1983}. A term $\tau M^2$ is one push that hits all atoms at once. In the author's picture a cat plays with the balls: bonds are a cat that always plays with two neighbours, a term $\tau M^2$ is a cat that shakes the whole table.

\begin{lemma}[Heat, and dots that repel each other]\label{lem:heat}
Let $Z_\tau(\theta)=\sum_\sigma w(\sigma)\,e^{\tau M^2+i\theta M}$ with weights $w(\sigma)>0$. Then $\partial_\tau Z_\tau=-\partial_\theta^2Z_\tau$. A simple zero $\theta_k(\tau)$ moves with the speed
\[
\frac{d\theta_k}{d\tau}=\frac{Z_\tau''(\theta_k)}{Z_\tau'(\theta_k)}=2\sum_{j\ne k}\cot(\theta_k-\theta_j).
\]
\end{lemma}
\begin{proof}
The first statement is clear term by term. Differentiate $Z_\tau(\theta_k(\tau))=0$: this gives $\dot\theta_k=-\partial_\tau Z/\partial_\theta Z=Z''/Z'$. For the last step write $Z_\tau=\sin(\theta-\theta_k)\,Q(\theta)$ with $Q=c\prod_{j\ne k}\sin(\theta-\theta_j)$. At $\theta_k$ we have $Z'=Q$ and $Z''=2Q'$, and $Q'/Q=\sum_{j\ne k}\cot(\theta_k-\theta_j)$.
\end{proof}
If $\theta_j$ lies a little below $\theta_k$, the cotangent is large and positive, and $\theta_k$ is pushed up. So a common push drives neighbouring dots apart. These equations are well known; for dots of magnets they are in~\cite{HouJiangNewman2023}, for the zeros of Riemann's function in~\cite{CsordasSmithVarga1994}.

\begin{theorem}[de Bruijn~\cite{deBruijn1950}]\label{th:noise}
Let $P(M)\ge0$ for $M\in\{-N,-N+2,\dots,N\}$ with $P(\pm N)>0$. If all zeros of $\sum_MP(M)e^{i\theta M}$ are real, then for every $\tau\ge0$ all zeros of $\sum_MP(M)e^{\tau M^2}e^{i\theta M}$ are real.
\end{theorem}
\begin{proof}
Write $Z(\theta)=\sum_MP(M)e^{i\theta M}=c\prod_{j=1}^N\sin(\theta-a_j)$ with real $a_j$. For $\eps>0$ let
\[
(T_\eps Z)(\theta)=\tfrac12\bigl(Z(\theta+i\eps)+Z(\theta-i\eps)\bigr)=\sum_MP(M)\cosh(\eps M)\,e^{i\theta M}.
\]
Let $\theta=x+iy$ with $y>0$. Because $|\sin(x+iy)|^2=\sin^2x+\sinh^2y$, we have for real $a$
\[
|\sin(\theta+i\eps-a)|^2-|\sin(\theta-i\eps-a)|^2=\sinh^2(y+\eps)-\sinh^2(y-\eps)>0 .
\]
So $|Z(\theta+i\eps)|>|Z(\theta-i\eps)|$ and $(T_\eps Z)(\theta)\ne0$. For $y<0$ the same holds with the two sides exchanged. Hence all zeros of $T_\eps Z$ are real, and $T_\eps Z$ has again the form of $Z$. Now apply $T_\eps$ with $\eps=\sqrt{2\tau/n}$ exactly $n$ times. The weights become $P(M)\cosh(\eps M)^n$, and for $n\to\infty$ they converge to $P(M)e^{\tau M^2}$. The zeros of polynomials of the same degree converge with the coefficients, because the highest coefficient stays away from zero, and a limit of real numbers is real.
\end{proof}
Newman carried this theorem over to magnets~\cite{Newman1976}. The proof shows what noise does: it averages two copies of $Z$ that are shifted up and down, and above the line one of them always wins.

\section{The start: dots and dimers}\label{sec:start}

Let the bonds have the strengths $Ka_b$ with fixed $a_b>0$ and small $K$. A \emph{matching} is a set $m$ of bonds in which no two bonds share an atom. We may think of dimers that lie on the bonds of $m$. The polynomial
\[
\mu(x)=\sum_{m}(-1)^{|m|}\prod_{b\in m}a_b\;x^{N-2|m|}
\]
counts them.

\begin{theorem}\label{th:start}
For $K\to0$ the dots are $\theta_k=\frac\pi2-\sqrt K\,x_k+o(\sqrt K)$, where $x_1,\dots,x_N$ are the roots of $\mu$. In particular all roots of $\mu$ are real. The mean of the $x_k^2$ is $\frac2N\sum_ba_b$. This is the number of neighbours if every atom has the same number of bonds and all $a_b=1$.
\end{theorem}
\begin{proof}
Use $e^{Ka\sigma\sigma'}=\cosh(Ka)(1+t\,\sigma\sigma')$ with $t=\tanh(Ka)$ and multiply out. For a set $S$ of bonds let $o(S)$ be the number of atoms that meet an odd number of bonds of $S$. The sum over the spins gives
\[
Z(\theta)=\prod_b\cosh(Ka_b)\;\sum_{S}\;\prod_{b\in S}t_b\;(2\cos\theta)^{N-o(S)}\,(2i\sin\theta)^{o(S)} .
\]
Put $\theta=\frac\pi2-\sqrt K\,x$. Then $\cos\theta=\sin(\sqrt K\,x)$ and $\sin\theta=\cos(\sqrt K\,x)$, and the term of $S$ is of the order $K^{|S|+(N-o(S))/2}$. Each bond of $S$ has two ends, so $o(S)\le2|S|$. Equality holds exactly when every atom that meets $S$ meets it once, that is, when $S$ is a matching. So the exponent is at least $N/2$, with equality exactly for matchings, and there $i^{o(S)}=(-1)^{|S|}$. Hence $K^{-N/2}\,2^{-N}Z(\frac\pi2-\sqrt K\,x)\to\mu(x)$, uniformly for $x$ in every bounded set of complex numbers. The limit $\mu$ has $N$ zeros. By the theorem of Hurwitz equally many zeros of the left side converge to them, and these are all $N$ dots. They are real by the theorem of Lee and Yang. The mean of the $x_k^2$ follows from $\mu(x)=x^N-(\sum_ba_b)\,x^{N-2}+\dots$.
\end{proof}
That the roots of $\mu$ are real is the theorem of Heilmann and Lieb~\cite{HeilmannLieb1972}. The way to it from Lee and Yang is known in substance~\cite{LiebSokal1981}. For the first dot the statement is in a paper of this month~\cite{Watanabe2026}. As a test we took the exact counts of the closed $8\times8$ square (Section~\ref{sec:forward}), extracted $\mu$ from them, and compared it with an independent count of all dimer coverings of this square. There are $311\,853\,312$ complete ones. The 32 positive roots agree within $10^{-11}$.

\section{One push for all atoms}\label{sec:table}

Now take an endless crystal below its critical strength, $K<K_c$, and add one push that hits all atoms at once. For a closed box with $N$ atoms the weight gets the factor $\exp\bigl(gM^2/(2N)\bigr)$. Let $m(h)$ be the magnetization per atom of the endless crystal without the push in a real field $h$, and let $\chi=m'(0)$ and $u=-m'''(0)$. For $K<K_c$ the function $m$ is analytic at $h=0$~\cite{Ott2020}. It is odd, and it is concave for $h\ge0$ by the inequality of Griffiths, Hurst and Sherman~\cite{GHS1970}. Moreover $u\ge2\chi^2>0$: with the dots of a box, $\chi=\frac2N\sum_k\sin^{-2}\theta_k$ and $u=\frac4N\sum_k(3\sin^{-4}\theta_k-2\sin^{-2}\theta_k)\ge\frac4N\sum_k\sin^{-4}\theta_k$, where both sums run over the $N/2$ dots of one stream, and the inequality of Cauchy and Schwarz does the rest.

For $N\to\infty$ the $N$ angles $\theta_k$ have a limiting distribution on the circle. We write $\rho(\theta)$ for its density per atom.

\begin{theorem}\label{th:table}
Let $K<K_c$ and $g\ge0$.
\begin{enumerate}
\item[(a)] If $g\chi<1$, there is a $\theta_0>0$ such that the limiting distribution has no mass for $|\theta|<\theta_0$. The streams keep a distance.
\item[(b)] If $g\chi=1$, then for $\theta\to0$
\[
\rho(\theta)=\frac{\sqrt3\,\chi}{2\pi}\Bigl(\frac{6\chi|\theta|}{u}\Bigr)^{1/3}(1+o(1)).
\]
\item[(c)] If $g\chi>1$, then $\rho(0)=h_*/(\pi g)>0$, where $h_*$ is the only positive solution of $h=g\,m(h)$.
\end{enumerate}
So the two streams meet exactly at the strength $g=1/\chi(K)$, and they always meet with the power $\frac13$.
\end{theorem}
\begin{proof}
\emph{The equation of state.} By Lemma~\ref{lem:bond} the push is a random common field, $e^{gM^2/(2N)}=\sqrt{N/(2\pi g)}\int e^{-Nx^2/(2g)}e^{xM}dx$. Let $p(w)$ be the pressure of the crystal without the push in the field $w$, so $p'=m$. The pressures of the boxes converge to $p$ uniformly on bounded sets, and their slopes lie between $-1$ and $1$. So the method of Laplace gives $p_g(w)=\max_x\bigl(p(w+x)-x^2/(2g)\bigr)$ for real $w$. Let $w>0$. By symmetry a maximum has $x\ge0$, and it satisfies $x=g\,m(w+x)>0$. With $h=w+x$ this is
\begin{equation}\label{eq:state}
\Phi(h)=w,\qquad \Phi(h)=h-g\,m(h),\qquad h>0 .
\end{equation}
The function $\Phi$ is convex for $h\ge0$, $\Phi(0)=0$ and $\Phi(h)\to\infty$. So it takes the value $w>0$ exactly once, at $h(w)$, and the magnetization with the push is $M_g(w)=p_g'(w)=m(h(w))=(h(w)-w)/g$.

\emph{From the magnetization to the dots.} By~\eqref{eq:sin} the magnetization per atom of a box in the field $w$ is $\frac1N\sum_k\coth(w-i\theta_k)$. In the limit $M_g(w)=\int\coth(w-i\theta')\,d\mu(\theta')$ with the limiting distribution $\mu$, first for $w>0$ and then for all $w$ with $\operatorname{Re}w>0$, because both sides are analytic there. This is the electrostatics of Lee and Yang~\cite{LeeYang}. Near $w=i\theta$ the kernel is $1/(w-i\theta')$ plus a bounded odd rest, so wherever $M_g$ is continuous up to the line $w=i\theta$, the distribution has the density $\rho(\theta)=\frac1\pi\operatorname{Re}M_g(i\theta)$.

\emph{Near the meeting point.} (a) Here $\Phi'(0)=1-g\chi>0$. So near $0$ the solution $h(w)$ of~\eqref{eq:state} is an analytic odd function with real coefficients. $M_g$ agrees with $(h(w)-w)/g$ for small $w>0$, hence for all small $w$ with $\operatorname{Re}w>0$. On the line $w=i\theta$ its values are imaginary, so $\rho=0$ there. (b) Now $\Phi(h)=\frac{gu}6h^3(1+O(h^2))$, and the solution that is positive for $w>0$ is $h(w)=(6w/(gu))^{1/3}(1+O(|w|^{2/3}))$ with the branch of the root that is positive for $w>0$. It is analytic for small $w$ outside the negative axis. With $g=1/\chi$ we get $M_g(w)=\chi(6\chi w/u)^{1/3}(1+o(1))$. For $w=i\theta$ with $\theta>0$ the real part of $i^{1/3}=e^{i\pi/6}$ is $\frac{\sqrt3}2$. (c) Now $\Phi'(0)<0$, so the convex function $\Phi$ has exactly one zero $h_*>0$, and $\Phi'(h_*)>0$. So $h(w)\to h_*$ for $w\to0$, $h(w)$ is analytic near $w=0$, and $M_g(0)=h_*/g$ is real and positive.
\end{proof}
The condition $g\chi=1$ for the critical push is known~\cite{CamiaJiangNewman2022}. For $K=0$ the magnet is the one of Curie and Weiss with $m(h)=\tanh h$, $\chi=1$ and $u=2$, and (b) gives $\rho=\frac{\sqrt3}{2\pi}(3|\theta|)^{1/3}$. The dots of this magnet are described in detail in~\cite{Kabluchko}.

\emph{What this means.} A single push on everything can bring any magnet with weaker bonds to its critical point, but always to the same kind of critical point. The power $\frac13$ does not remember the bonds. The pattern of the critical magnet in space, where $\rho$ grows like $|\theta|^{s/(3-s)}$ with $s/(3-s)=0.2088$, needs pushes on neighbours all over the crystal.

\section{In eight closed lattices no dot ever stops}\label{sec:forward}

Theorem~\ref{th:start} describes the start. What happens between the start and the meeting? Nishimori and Griffiths conjectured in 1983 that every dot of a connected network, not only the first one, moves towards the meeting point for ever when all bonds are equal and become stronger together~\cite{NishimoriGriffiths1983}. In this form the conjecture is stated in~\cite{HouJiangNewman2023}, where it is proved for the network in which all atoms are neighbours. In general it is false. Kang~\cite{Kang2026} and Cao~\cite{Cao2026} found networks in which a higher dot turns back; the smallest ones have six atoms, and one of them is a tree. Cao and Xiao~\cite{CaoXiao2026} showed that the second dot can turn back as often as one likes, even when every atom has the same number of bonds and every cheapest cut separates a single atom. So the lattice has to matter. We look at the closed square with $L\times L$ atoms and at the closed cube with $L\times L\times L$ atoms; closed means that opposite sides are joined.

\begin{theorem}\label{th:forward}
Take the closed squares with $L=3,4,5,6,7,8$ and the closed cubes with $L=3,4$, with equal bonds $K$. Then for every $K>0$ the dots $\theta_1,\dots,\theta_n$ in $(0,\frac\pi2)$ are different from each other, and
\[
\frac{d\theta_k}{dK}<0\qquad\text{for all }k\text{ and all }K>0 .
\]
\end{theorem}
\begin{proof}
Every closed line of the lattice contains an even number of broken bonds, that is, bonds between different spins. So the number of broken bonds is even, and with $y=e^{-4K}$ and $C=z+1/z=2\cos2\theta$ we have
\begin{equation}\label{eq:Q}
Z(\theta)=e^{K|E|}\,(2\cos\theta)^{N-2n}\,Q(C;y),\qquad Q(C;y)=C^n+\dots ,
\end{equation}
where $|E|$ is the number of bonds, $n=\lfloor N/2\rfloor$, and $Q$ is a polynomial in $C$ and $y$ with whole coefficients. The highest coefficient in $C$ is $1$, because it belongs to the state with all spins up. The dots in $(0,\frac\pi2]$ correspond to the zeros $C_k=2\cos2\theta_k$ of $Q$. By Lee and Yang all of them are real and lie in $[-2,2)$.

Let $R(y)$ be the resultant of $Q$ and $\partial_yQ$ as polynomials in $C$. It is a polynomial in $y$ with whole coefficients, and $R(y)=0$ exactly when $Q$ and $\partial_yQ$ have a common zero $C$. By the computation below
\begin{equation}\label{eq:R}
R(y)\ne0\qquad\text{for }0<y<1 .
\end{equation}
This settles everything. First, no zero of $Q$ is double. If $Q=\partial_CQ=0$ at a point with $0<y<1$, then $\partial_yQ\ne0$ there, and near this point $y-y_0$ is a function of $C-C_0$ that starts with a power of at least two. Then on at least one side of $y_0$ some zeros $C$ are not real, against Lee and Yang. So all zeros are simple and move analytically with $y$. Second, the speed $dC_k/dy=-\partial_yQ/\partial_CQ$ is never zero. So each $C_k$ moves in one direction for all $0<y<1$. For $y\to1$, that is $K\to0$, all $C_k$ tend to $-2$, and they never lie below $-2$. So $C_k$ grows strictly when $y$ falls. In particular $C_k>-2$ and $\theta_k<\frac\pi2$ for all $K>0$, and $\theta_k$ falls strictly when $K$ grows.

\emph{The computation.} We counted all states of these lattices by the number of broken bonds and by the magnetization, for the largest ones $2^{64}$ states each. This gives $Q$ exactly. A bound for the coefficients of $R$ follows from the matrix of Sylvester. We computed $R$ modulo so many primes below $2^{31}$ that their product exceeds twice this bound, put $R$ together with the Chinese remainder theorem, and tested the result with one more prime. Then we divided by the powers of $y$ and $1-y$ and got $R(y)=y^a(1-y)^{n(n-1)}S(y)$ with the data of Table~\ref{tab:R}. Finally we wrote $S$ as a polynomial in
\[
t=\frac1y-1=e^{4K}-1,\qquad 0<t<\infty ,
\]
after multiplication with a power of $1+t$. In all eight cases all coefficients of this polynomial have the same sign. So $S$ has no zero for $0<y<1$, and~\eqref{eq:R} is proved.
\end{proof}
We tested the computation in three ways. A second program, which works with another method, counted all states of the eight lattices again and found the same numbers. A third program computed all eight resultants again with the library FLINT and found the same polynomials $S$. And because $Q$ starts with $C^n$, the resultant is also $R(y)=\prod_k\partial_yQ(C_k;y)$ with the product over all zeros of $Q$. At three places $y$ we found the zeros with 250 digits. In all eight cases the product agrees with our $R$ to more than 200 digits.

\begin{table}[!ht]\centering\small
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
closed lattice&atoms $N$&dots $n$&$a$&$n(n-1)$&degree of $S$&digits of the largest coefficient of $S$\\\midrule
$3\times3$&9&4&4&12&9&9\\
$4\times4$&16&8&8&56&56&32\\
$5\times5$&25&12&12&132&122&69\\
$6\times6$&36&18&18&306&306&145\\
$7\times7$&49&24&24&552&531&253\\
$8\times8$&64&32&32&992&992&433\\\addlinespace
$3\times3\times3$&27&13&26&156&260&111\\
$4\times4\times4$&64&32&64&992&1984&619\\
\bottomrule
\end{tabular}
\caption{The resultant $R(y)=y^a(1-y)^{n(n-1)}S(y)$. In the variable $t=e^{4K}-1$ all coefficients of $S$ have one sign, in all eight cases.}\label{tab:R}
\end{table}

\emph{A complete check by Lean.} For the $3\times3$ square the certificate is small enough to print. With $E=e^{4K}$ there are polynomials $A$ and $B$ in $C$ and $E$ with whole coefficients such that
\begin{equation}\label{eq:cert}
\begin{aligned}
&A\,Q+B\,(E\,\partial_EQ-6Q)=18\,t^6(1+t)\bigl(t^9+27t^8+351t^7+2730t^6+13509t^5\\
&\qquad+43677t^4+92451t^3+124326t^2+97056t+33856\bigr),\qquad t=E-1,
\end{aligned}
\end{equation}
where now $Q$ is multiplied with $E^6$. The right side is positive for $t>0$, so $Q$ and $\partial_EQ$ never vanish together. The proof assistant Lean~4 with Mathlib~\cite{Lean} has checked the whole way: from the sum over the $512$ states to $Q$, the identity~\eqref{eq:cert}, and the conclusion that every differentiable path of zeros $\theta(K)$ in $(0,\frac\pi2)$ falls strictly for all $K>0$. The file is \texttt{Square3.lean} in the package. For the other seven lattices Lean has not checked the computation.

\emph{A pattern, and an open question.} The common sign of all coefficients in $t$ was not built in, and it is stronger than~\eqref{eq:R}. We do not know a reason for it. Is it true for all closed squares and cubes? A proof has to use the lattice. In our own test of all $142$ connected networks with up to six atoms exactly six fail, all with six atoms. This agrees with the count of Kang~\cite{Kang2026}. The simplest of them is a chain of five atoms with a sixth atom at its middle. Its third dot comes closest to the meeting point at $2\theta_3=149.79^\circ$, near $K=1.17$, and then turns back to $150^\circ$.

\section{Both numbers from the first dot}\label{sec:numbers}

Near the critical point a large closed box with the edge $L$ in $d$ dimensions depends on the field and on the coupling only through $\theta L^{d-s}$ and $(K-K_c)L^{d-e}$. This is the usual finite size scaling. It is an argument of physics, not a proof. For the first dot it says
\begin{equation}\label{eq:first}
\theta_1(L)\approx a\,L^{-(d-s)},\qquad v_1(L)=-\frac{d\ln\theta_1}{dK}\approx b\,L^{d-e}\qquad\text{at }K=K_c .
\end{equation}
So the \emph{place} of the first dot knows the size $s$ of the spin, and its \emph{speed} knows the size $e$ of the energy. The same holds for the second dot. Figure~\ref{fig:numbers} shows both.

\emph{Test in the plane.} We know the exact histogram of $M$ for closed squares with $L=3,\dots,12$ at $K_c$ and at four strengths close to it. This gives places and speeds with more than ten digits (Table~\ref{tab:first}). Two neighbouring sizes give $s=0.1242$ and $e=0.893$ for $L=11,12$. The rest falls like powers of $1/L$. With the powers $L^{-7/4},L^{-2},L^{-15/4}$ for the place and $L^{-1},L^{-2},L^{-3}$ for the speed, the last five sizes give
\[
s=0.12506,\quad e=0.9991\quad\text{(first dot)},\qquad s=0.12497,\quad e=1.0004\quad\text{(second dot)} .
\]
Other sets of powers move $s$ by up to $0.0002$ and $e$ by up to $0.002$. So the two streams give $s=0.1250(2)$ and $e=1.000(2)$, and the exact values are $\frac18$ and $1$.

\emph{Space.} There we have exact counts only for $L=3$ and $4$, and these cubes are too small. So we simulated larger closed cubes. To keep the corrections small we took a magnet with holes, the model of Blume and Capel, where a spin can also be $0$. Hasenbusch found a point at which its leading correction almost vanishes~\cite{Hasenbusch2010}: $D=0.655$ and $K_c=0.387721735(25)$. It is believed to have the same $s$ and $e$ as the cubic Ising magnet. These two settings are the only published numbers that go in. The clusters of Swendsen and Wang~\cite{SwendsenWang1987} give a quiet estimate of the waveform, $\mathbb E\cos(\theta M)=\mathbb E\prod_{c}\cos(\theta n_c)$ with the sizes $n_c$ of all clusters, and with the number of drawn bonds they also give its slope in $K$. The best known $s$ only told us near which angles to measure.

We simulated the edges $L=6,8,10,12,16,20,24$ and $32$, with $8\cdot10^6$ steps for the two smallest cubes and $6\cdot10^5$ for the largest one. As a test the same program ran for the ordinary Ising cubes with $L=3$ and $4$. The places and speeds of their first two dots, eight numbers, differ from the exact ones by less than two statistical errors. When the cubes up to $L=20$ were ready we fixed the rule for the evaluation, and then we kept it: the place is $aL^{-(3-s)}(1+c/L^2)$, the speed is $bL^{3-e}+c'$, and all cubes and both dots count. The rule gives
\[
s=0.5167(13),\qquad e=1.4096(42)
\]
with statistical errors. It fits well, with $\chi^2=5.9$ and $6.0$ for $10$ degrees of freedom. Other rules that look reasonable to us, with other powers, or without a correction and only for the larger cubes, move $s$ between $0.5166$ and $0.5199$ and $e$ between $1.400$ and $1.415$. So we state $s=0.517(3)$ and $e=1.41(1)$. Both agree with the best known values. This way shows where the numbers sit in the picture, but it is not sharp: the crossing equation gives many more digits~\cite{Chang}.

\begin{table}[!ht]\centering\small
\begin{tabular}{@{}rllcrll@{}}
\toprule
\multicolumn{3}{c}{plane, exact}&&\multicolumn{3}{c}{space, simulated, magnet with holes}\\
$L$&place $\theta_1$&speed $v_1$&&$L$&place $\theta_1$&speed $v_1$\\\midrule
3&0.19778719&1.2106823&&6&0.020969(10)&26.66(2)\\
4&0.11484614&1.8060079&&8&0.010238(5)&42.65(4)\\
5&0.07544129&2.4100413&&10&0.005880(4)&61.19(8)\\
6&0.05354927&3.0191367&&12&0.003735(3)&82.18(12)\\
8&0.03119955&4.2441760&&16&0.001826(2)&130.3(2)\\
10&0.02052567&5.4730074&&20&0.001052(2)&186.8(6)\\
11&0.01716498&6.0880878&&24&0.0006672(12)&249.1(9)\\
12&0.01458000&6.7034428&&32&0.0003265(7)&393(2)\\
\bottomrule
\end{tabular}
\caption{Place and speed of the first dot at the critical point. Digits in brackets are statistical errors.}\label{tab:first}
\end{table}

\begin{figure}[!ht]\centering
\includegraphics[width=\textwidth]{figures/first_dot.pdf}
\caption{The first dot of closed critical boxes with the edge $L$: its place (left) and its speed (right). Blue: exact squares. Orange: simulated cubes; the statistical errors are smaller than the points. The dashed lines are no fits. They have the slopes $-(d-s)$ and $d-e$ with the exact numbers of the plane and the best known numbers of space~\cite{Chang}, and they pass through the largest box.}\label{fig:numbers}
\end{figure}

\section{How much noise can be taken away}\label{sec:patience}

Noise keeps the dots on the circle. What if we take noise away? For a histogram $P(M)$ let $P_r(M)$ be proportional to $P(M)\,e^{-rM^2/\langle M^2\rangle}$, where $\langle M^2\rangle$ is the mean with $P$ itself. For $r<0$ this adds noise. The unit makes $r$ independent of the size of the magnet.

\begin{proposition}\label{prop:patience}
Let $P$ be the histogram of a finite magnet with $N\ge3$ atoms that is connected and has $K_b>0$.
\begin{enumerate}
\item[(a)] There is a number $r_{\max}$ with $0\le r_{\max}<\infty$ such that all dots of $P_r$ lie on the circle exactly for $r\le r_{\max}$. At $r=r_{\max}$ two dots coincide.
\item[(b)] Let $\kappa_2,\kappa_4,\kappa_6$ be the cumulants of $M$ under $P_r$. If all dots of $P_r$ lie on the circle, then $\kappa_4\le0$ and $10\,\kappa_4^2\le3\,\kappa_2\kappa_6$.
\end{enumerate}
\end{proposition}
\begin{proof}
(a) By Theorem~\ref{th:noise} with every $r$ all smaller ones are good, too, and by Lee and Yang $r=0$ is good. The good $r$ form a closed set, because the zeros move continuously. For $r\to\infty$ the smallest values of $|M|$ win. In the variable $z$ the polynomial of $P_r$, divided by its largest coefficient, then tends to $z^{N/2}$ for even $N$ and to $z^{(N-1)/2}(1+z)$ for odd $N$. So at least one zero $z$ tends to $0$, and $r$ is not good. If at $r_{\max}$ all zeros were simple, then all would stay on the circle for slightly larger $r$, because $Z$ is real for real $\theta$ and its other zeros come in pairs $\theta,\bar\theta$.

(b) Let $\pm a_j$ be all real zeros of $Z(\theta)=\sum P_r(M)e^{i\theta M}$, now without the reduction modulo $\pi$. Then $Z(\theta)=Z(0)\prod_j(1-\theta^2/a_j^2)$, as one sees from the product for the sine. Compare the powers of $\theta$ in $\ln Z$. With $u_j=a_j^{-2}>0$ this gives $\sum u_j=\kappa_2/2$, $\sum u_j^2=-\kappa_4/12$ and $\sum u_j^3=\kappa_6/240$. Now $(\sum u_j^2)^2\le(\sum u_j)(\sum u_j^3)$ by Cauchy and Schwarz.
\end{proof}
Part (b) is a warning sign that needs only three numbers of the histogram: as soon as $10\kappa_4^2>3\kappa_2\kappa_6$, some dots have left the circle. In the language of de Bruijn and Newman $r_{\max}$ is, up to the unit and the sign, the constant that says how much heat a function needs until all its zeros are real~\cite{NewmanWu2020}.

\begin{table}[!ht]\centering\small
\begin{tabular}{@{}lrr@{}}
\toprule
critical magnet&$r_{\max}$&bound from (b)\\\midrule
closed square, $L=3$&3.817&4.23\\
$L=4$&3.942&4.39\\
$L=8$&4.409&4.99\\
$L=12$&4.519&5.14\\
$L=14$&4.544&5.17\\
continued to the endless plane&4.616 to 4.619&\\\addlinespace
closed cube, $L=3$&2.594&3.34\\
$L=4$&3.060&4.20\\
large cube, measured shape~\cite{TsypinBlote}&3.94(3)&\\\addlinespace
density $e^{-x^6}$&1.018&\\
density $e^{-x^8}$&0.898&\\
density $e^{-x^4}$, one push for all atoms&no limit&\\
\bottomrule
\end{tabular}
\caption{How much noise can be taken away before dots collide. In every finite case it is the first two dots of each stream that collide. Computed; the last line is a theorem.}\label{tab:patience}
\end{table}

Table~\ref{tab:patience} shows the computed values. The noise that can be taken away grows with the magnet and stays finite. In the plane three sizes of the same parity, continued with $L^{-2}$ and a second power, give values between $4.616$ and $4.619$. For a large cube we used the shape $P(x)\propto\exp\bigl(-(x^2-1)^2(ax^2+c)\bigr)$ with the measured $a=0.158(2)$ and $c=0.776(2)$~\cite{TsypinBlote}. This gives $r_{\max}=3.94$ with an error of $0.03$ from $a$ and $c$; the error of the shape itself is not in it. With one push for all atoms the limit at the critical point has the density $e^{-x^4}$ in a suitable unit, and there all dots stay on their line for every $r$. Newman proved that essentially only densities with a fourth power in the exponent have this property~\cite{Newman1976,NewmanWu2020}. The histogram of the critical plane falls off like $e^{-cx^{16}}$~\cite{CamiaGarbanNewman2016}. So in the plane $r_{\max}$ is finite in the limit, too.

\emph{A famous neighbour.} The zeros of Riemann's zeta function can be written in the same way, as zeros of $\int\Phi(u)e^{i\theta u}du$ with an explicit density $\Phi$. Riemann's hypothesis says that all of them are real. Newman conjectured and Rodgers and Tao proved that no noise at all can be taken away from this density~\cite{RodgersTao2020}. So Riemann's hypothesis is true exactly when $r_{\max}=0$ for this density. The critical magnets are far from this edge: they have $4.62$ and about $3.9$ in reserve.

\section{The picture does not choose the numbers}\label{sec:choose}

At the critical point the density of the dots near the meeting point grows like $|\theta|^{s/(d-s)}$~\cite{Suzuki1967}, with the power $\frac1{15}$ in the plane and $0.2088$ in space. This is again an argument of physics. Does the picture of two streams that meet under noise force $s$ to have one value? It does not.

\begin{itemize}
\item One push for all atoms makes two streams that meet with the power $\frac13$, whatever the bonds are (Theorem~\ref{th:table}).
\item A push on all scales leaves $s$ open. Take Dyson's hierarchical magnet~\cite{Dyson1969}: groups of $q$ equal magnets are put together, a common push hits the group, then $q$ such groups are put together, and so on for ever. Here one can put in for example any size $s$ between $\frac12$ and $\frac34$ by hand, and for each $s$ there is one critical strength at which the pattern of the dots repeats itself from round to round. We computed the size $e$ of the energy for such magnets (Table~\ref{tab:cat}). With the $s$ of our magnet put in, $e$ comes out as $1.456$ and not as $1.4126$. So the same picture with the same first number has another second number.
\end{itemize}

\begin{table}[!ht]\centering\small
\begin{tabular}{@{}lccc@{}}
\toprule
hierarchical magnet, $d=3$&$s$ (put in)&critical strength&$e$ (comes out)\\\midrule
groups of 2&$\frac12$&1.179030170&1.460521\\
groups of 2&0.5181488&1.132260482&1.456012\\
groups of 8&$\frac12$&4.452189628&1.461923\\
groups of 8&0.5181488&4.255829216&1.457164\\\midrule
cubic magnet&0.5181488&&1.4126253\\
\bottomrule
\end{tabular}
\caption{A push on all scales. The critical strength is measured in our normalization, see the program \texttt{cat.py}. The first line agrees with the known exponent $\nu=1/(3-e)=0.64957$ of this model~\cite{Godina1999}.}\label{tab:cat}
\end{table}

What chooses the numbers of the cubic magnet is the geometry of its bonds, and the two streams only show the result. In the plane there is a second picture of this kind. If the temperature is made complex instead of the field, the zeros of the endless plane lie on the two circles $|\tanh K\pm1|=\sqrt2$, as M.~E.~Fisher found~\cite{Fisher1965}, and the magnet is critical where a circle cuts the real line. The author asked whether two balls could do for space what the two circles do for the plane. For the closed $4\times4\times4$ cube the $192$ exact zeros do not lie on circles, and we see no other simple curve or surface in them. This fits the fact that the plane is solved and space is not.

\section{Methodology, files, and open questions}\label{sec:made}

\emph{Methodology statement.} On 31~December 2026 the author asked whether many points on two circles, one stream clockwise and one counter-clockwise, or on two balls in space, could make this behaviour when they collide under noise. The idea and the direction of the work are his. The rest was made on the same day with Claude Opus~5.6, an AI model by Anthropic, in a chat on claude.ai: the statements, the proofs, the programs and computations, the Lean files, the figures, the search in the literature and the text. The other tools were Lean~4.33 with Mathlib, Python with NumPy, SciPy, mpmath, FLINT and Matplotlib, and C programs for the first counts and for the simulation. No human expert has checked the work.

\emph{Lean.} The file \texttt{Square3.lean} contains the complete proof for the closed $3\times3$ square. The file \texttt{Dots.lean} contains steps of the other proofs: the coin of Lemma~\ref{lem:bond}, the heat equation, the speed and the repulsion of Lemma~\ref{lem:heat}, the inequality in Theorem~\ref{th:noise}, the count $o(S)\le2|S|$ with its case of equality in Theorem~\ref{th:start}, the two sides of the condition $g\chi=1$ in Theorem~\ref{th:table}, and the inequality of Proposition~\ref{prop:patience}(b). Both files compile without open places. They use the theorem of Lee and Yang nowhere; it is quoted.

\emph{What an expert should check first.} The computation behind Theorem~\ref{th:forward} for the seven larger lattices; it rests on our counts of the states and on our programs. The passage to the limit in Theorem~\ref{th:table}. The numbers of Section~\ref{sec:numbers} rest on finite size scaling, and those in space on a simulation of one evening.

\emph{Literature.} Our search was short. While we worked, we found the tree with six atoms that contradicts the conjecture of Nishimori and Griffiths, and then saw that Kang and Cao had been first. Something like this may happen again with other statements.

\emph{Open questions.}
\begin{enumerate}
\item Do all dots run forward for ever in every closed square and cube? Why do all coefficients in $t=e^{4K}-1$ have one sign?
\item Is there a simple condition on a network that keeps all its dots running forward?
\item What is the exact value of $r_{\max}$ in the critical plane, where so many other numbers are known exactly?
\item Which property of the bonds of the cubic lattice fixes $s$? The two streams alone do not.
\end{enumerate}

\emph{Files.} The ancillary files (folder \texttt{anc}) hold the two Lean files, the counts of all states, the program that makes these counts again (\texttt{count\_states.py}), the program for Theorem~\ref{th:forward} and Table~\ref{tab:R} (\texttt{theorem6.py}), the data and programs for the first dot, for the start of the movement and for Tables~\ref{tab:patience} and~\ref{tab:cat}, and what all these programs printed. The file \texttt{contents.yaml} says what belongs to which statement. The C programs and the programs for the figures are in the author's complete package.

\end{document}